\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={The classifying topoi of rings with irreducible or zero-dimensional spectrum are not locally coherent},
 pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\m}{\mathfrak m}
\newcommand{\Irr}{\mathcal I}
\newcommand{\Dim}{\mathcal D}
\newcommand{\Loc}{\mathcal L}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}
\title{The classifying topoi of rings with irreducible or zero-dimensional spectrum are not locally coherent}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}
\begin{document}
\maketitle

\begin{abstract}
In the classifying topos of commutative rings with prime nilradical,
the initial object is the only quasi-separated object. In the classifying
topos of zero-dimensional rings every quasi-compact object is supported
where some fixed positive integer vanishes. The latter assertion also
holds for local rings of dimension zero, with either convention on the
zero ring in both cases. We determine exactly which finite type affine
schemes over $\Z$ give quasi-compact objects in each topos.
\end{abstract}

\section{The finiteness question}

Grothendieck asserts that two subtopoi of the classifying topos of rings
fail to be coherent, and asks about points
\cite[pp.~39, 41--42, items 8, 10, 12]{G}.
Hua asks whether this holds for rings with irreducible spectrum and
for rings with zero-dimensional spectrum
\cite[Problem 8, p.~448]{H}. His ultraproduct argument excludes
first-order axioms in the language of rings. A coherent presentation
of a topos could use a different language and even different sorts.
We address that issue by testing fibre products and covers inside
the topoi.

All rings are commutative with unit. Write $\Irr$ for the classifying
topos of rings with prime nilradical, so the spectrum is nonempty.
Write $\Dim$ for that of rings of dimension at most zero, and $\Loc$
for its local variant in which every element is invertible or nilpotent.
For $\Dim$ and $\Loc$ we allow the zero ring or exclude it by an extra
axiom, as specified. In each topos write $H_A$ for the sheafified
representable of $\Spec A$ on the site of finite type affine schemes
over $\Z$, and $\mathcal O$ for the generic ring.

\begin{theorem}\label{main}
\begin{enumerate}
\item In $\Irr$, the object $H_A$ is quasi-compact exactly when the
irreducible components of $\Spec A$ are pairwise disjoint.
Every quasi-separated object is initial.
\item In $\Dim$ and $\Loc$, with either convention on the zero ring,
$H_A$ is quasi-compact exactly when $A$ is finite as a set.
For each quasi-compact object $K$ there is an integer $d>0$ such that
$d\cdot 1=0$ in $\mathcal O$ over $K$.
\end{enumerate}
Thus none of these topoi is locally coherent. Their presenting
topologies all admit covers without finite subcovers.
\end{theorem}

A quasi-compact object is one for which each jointly epimorphic family
has a finite subfamily still jointly epimorphic. An object $K$ is
quasi-separated if $U\times_K V$ is quasi-compact whenever $U,V$ are
quasi-compact. We use the definitions of SGA~4
\cite[VI, 1.1, 1.13, 2.1--2.3]{SGA}. In particular a locally coherent
topos has a generating family of objects with both properties.

The first criterion gives the exact boundary of Grothendieck's
finite-subcover assertion on p.~39. The presheaf description used
below also follows from Beke's theorem on presheaf type
\cite[Thm.~1.1]{Beke}. Indeed we have enough points, and any ring
with prime nilradical is the filtered union of its finitely generated
subrings, all of which have prime nilradical. Beke's coherence
criterion \cite[Thm.~2.1]{Beke} tests finite diagrams of representables.
Here the obstruction occurs over
\emph{every} noninitial object. It comes from an integral curve over
a finite residue field which splits into two intersecting components
after a quadratic extension. In dimension zero the obstruction instead
comes from taking arbitrarily thick neighbourhoods of a closed point.

\section{The sites and their points}

We recall the presentations to specify which geometric theories we
use. For $\Irr$ exclude $1=0$ and impose
\[
 xy=0\ \vdash_{x,y}\ \bigvee_{n\ge1}(x^n=0\ \lor\ y^n=0).
\]
Applying this to powers of $x$ and $y$ treats all nilpotent products.
For $\Dim$ and $\Loc$, respectively, impose
\begin{align}
 \top&\ \vdash_x\ \bigvee_{n\ge1}\exists y\ (x^n=x^{n+1}y),
 \label{power}\\
 \top&\ \vdash_x\ (\exists y\ xy=1)\ \lor\ \bigvee_{n\ge1}(x^n=0).
 \label{local}
\end{align}
Adjoin $1=0\vdash\bot$ to either theory to exclude the zero ring.
The sequent \eqref{local} implies \eqref{power}. In a nonzero model of
\eqref{local} the nilradical is the unique maximal ideal.

For clarity, \eqref{power} is the idempotent condition of
\cite[p.~42]{G}. From $x^n=x^{n+1}y$ put $e=(xy)^n$ and $g=ey$.
Then $e^2=e$, $xg=e$, $eg=g$ and $(1-e)x^n=0$.
Conversely these identities give $x^n=x^{n+1}g$. Two such idempotents
satisfy $e=e'e$ and $e'=ee'$ by raising $xg=e$ and $xg'=e'$ to
sufficiently high powers. The inverse of $ex$ in the $e$-factor is unique.
In sets, reducing \eqref{power} modulo any prime yields a field. Conversely,
if every prime is maximal, the multiplicative set
$\{x^n(1-xy):n\ge0,\ y\in A\}$ must contain zero.
A prime disjoint from it would give a field in which $x$ is nonzero
but has no inverse. Multiplication by $x$ handles $n=0$.

Take a small skeleton $C$ of the above affine site. Its topology
is generated by the families interpreting the sequents. Thus for
\eqref{power} at $x\in A$ take the maps corresponding to
\[
 A\longrightarrow A[y]/(x^n-x^{n+1}y),\qquad n\ge1.
\]
For \eqref{local} take $A[1/x]$ and $A/(x^n)$, and for $\Irr$
at $xy=0$ take $A/(x^n)$ and $A/(y^n)$. Excluding zero gives the
empty cover of $\Spec 0$. These descriptions follow from the
site form of Diaconescu's theorem \cite[Thm.~1.1.34]{Car}.
Indeed a finite-limit-preserving functor out of $C$ is determined
by its ring on the affine line, since each finite presentation gives
an equalizer of polynomial maps. The displayed covers express
precisely continuity for the given axioms. Sheafification preserves
finite limits. In particular
\[
 H_A\times_{H_D} H_B=H_{A\otimes_D B},\qquad
 p_R^*H_A=\Hom(A,R)
\]
for the point $p_R$ of a set model $R$. These identifications are
natural also in $R$.

As Hua observes \cite[pp.~49, 448]{H}, the theorem of Makkai and Reyes
\cite[Thm.~6.2.4]{MR} gives enough points. Indeed $C$ has finite limits
and countably many arrows, and the specified generating families
are countably many, each countable. This also applies after combining
countably many such lists of axioms.

We record two useful consequences. A covering sieve on $\Spec A$ for
a finite type \emph{model} $A$ contains the identity, by testing at
$p_A$. Thus $H_A$ is supercompact, meaning that a single member of
any cover suffices. In detail, refine a cover by all maps from
sheafified representables into its members and evaluate at $p_A$.
The identity lifts through some $H_B$ by a ring map $B\to A$.
For any sheaf $F$ the map $F(A)\to p_A^*F$ is a bijection, since
the category of finite presentations mapping into $A$ has the final
object $A\to A$. Hence the lift gives an actual section of one
member over $H_A$.

For $\Loc$ the local Artinian test suggested in \cite[p.~41]{G}
suffices. For a nonzero model $R$ and $A\to R$ let $\mathfrak p$ be
the inverse image of the nilradical. All elements outside
$\mathfrak p$ map to units, and the finitely many generators of
$\mathfrak p$ have nilpotent images. Thus the map factors as
\[
 A\longrightarrow A_{\mathfrak p}/\mathfrak p^k A_{\mathfrak p}
 \longrightarrow R
\]
for some $k$. The middle ring is local Artinian. For any sieve on
$\Spec A$ this factorization carries a lift of the middle map
through the sieve to a lift of the given map. Since points detect
covers, testing all such local Artinian maps suffices, with the
zero model added if allowed.

\section{Intersecting components and quasi-separation}

\begin{lemma}\label{qcI}
In $\Irr$ the family of maps $H_{A/I}\to H_A$ for $\sqrt I$ prime
covers $H_A$. It has a finite subcover exactly when no two irreducible
components of $\Spec A$ meet.
\end{lemma}

\begin{proof}
Every map to a model has kernel with prime radical. The assertion
about covering follows from enough points. Equivalently, one can use
Noetherian induction on quotients of $A$. If the nilradical is
proper and nonprime, take nonnilpotent $x,y$ with $xy=0$, passing
to powers as necessary. The generating cover then consists of
proper quotients. The zero ring has the empty cover.

Suppose $I_1,\ldots,I_r$ suffice. At a maximal ideal $\m$ test the
maps to the local Artinian rings $A_\m/\m^j A_\m$ for all $j\ge1$.
Some $I_i$ maps to zero for arbitrarily large $j$. Krull intersection
\cite[Tag 00IP]{Stacks} gives $I_i A_\m=0$. Hence $A_\m$ has prime
nilradical, being a nonzero localization of $A/I_i$. If two components
met, a maximal ideal containing their two minimal primes would
contradict this assertion.

Conversely the finitely many disjoint components are clopen. The
corresponding factors of $A$ have prime nilradical, and any map
to a model factors through one of them because the model has no
nontrivial idempotent. This gives a finite subcover, also when the
spectrum is empty.
\end{proof}

Each member of the cover is supercompact, so the lemma proves the
first quasi-compactness criterion. It also recovers the presheaf
presentation directly. The finite type models form a dense full
subsite with trivial induced topology, so the comparison lemma
\cite[III, Thm.~4.1]{SGA} applies.

\begin{proposition}
No noninitial object of $\Irr$ is quasi-separated.
\end{proposition}

\begin{proof}
We first find a finite field over which to test the object. Then we
construct a quasi-compact object over that field whose fibre
square is not quasi-compact by Lemma~\ref{qcI}. The field diagonal will
exhibit this product as a summand of the product over the given object.

If $K$ is noninitial, some $H_A$ with $A$ a finite type model maps
to it by the dense presentation. For a closed point of $\Spec A$
the residue field $k$ is finite \cite[\S10.35, Prop.~10.35.19]{Stacks}.
We obtain $H_k\to K$. Let $L/k$ be quadratic with conjugation
$\sigma$, and take the finite type domain
\[
 B=k+tL[t]\subset L[t].
\]
Indeed $B=k[t,at]$ for $a\in L\setminus k$. The object $H_B$ is
supercompact. We claim that $H_B\times_{H_k}H_B$ is not quasi-compact.

The injection $B\hookrightarrow L[t]$ induces an injection
\[
 B\otimes_k B\ \lhook\joinrel\longrightarrow\
 L[s]\otimes_k L[t]\ \simeq\ L[s,t]\times L[s,t].
\]
The two coordinates multiply the polynomial factors, conjugating
the coefficients of the second factor in the second coordinate.
The two prime kernels are incomparable. In fact
$(at)\otimes t-t\otimes(at)$ vanishes in the first coordinate alone,
and replacing $a$ in the first term by $\sigma(a)$ reverses the roles.
Their intersection is zero, so they are exactly the two minimal
primes. Both lie in the kernel of evaluation at $s=t=0$ because both
evaluations agree there. The claim follows from Lemma~\ref{qcI}.

Finally, in the cartesian square
\[
\begin{array}{ccc}
 H_B\times_{H_k}H_B &\longrightarrow& H_k\\
 \big\downarrow &&\big\downarrow{\scriptstyle\Delta}\\
 H_B\times_K H_B &\longrightarrow& H_k\times H_k
\end{array}
\]
the right arrow is complemented. Indeed $k\otimes_\Z k$ is a product
of copies of $k$ by separability over its prime field, and multiplication
is one projection. The factor decomposition gives a coproduct here
since each model has connected spectrum, as is also seen pointwise
in the presheaf presentation. Pullback makes the left arrow
complemented too. A complemented subobject of a quasi-compact object
is quasi-compact, by adjoining its complement to a cover. Consequently
$H_B\times_K H_B$ is not quasi-compact.
\end{proof}

For a small explicit cover even the square of $H_{\Z[i]}$ over $1$
suffices. In its coordinate ring $\Z[X,Y]/(X^2+1,Y^2+1)$ the product
$(X-Y)(X+Y)$ vanishes. The cover by the vanishing of powers of these
two factors has no finite subcover. Modulo $2^j$ the ring is local
Artinian, as its reduction modulo $2$ has just one prime. For $u=X-Y$
one has $u^2=-2(1+XY)$ and $u^3=-4u$. The basis $1,X,Y,XY$ now
shows that $u$ has nilpotence index $j+1$, and $Y\mapsto-Y$ gives
the same index for $X+Y$.

\section{Uniform bounds in dimension zero}

\begin{proof}[Proof of Theorem~\ref{main}, part 2]
We use the same local Artinian tests twice. The bound from
\eqref{power} applies to any element on $H_A$, but only integer
elements will be needed on an arbitrary object.

Suppose $H_A$ is quasi-compact. For $x\in A$ there is an $N\ge1$
such that $x^N=x^{N+1}y$ has a solution after every map to a model.
Indeed take a finite subcover of \eqref{power} over $H_A$ and
increase the exponents to a common bound. If $x\in\m$ for a maximal
ideal $\m$, then $1-xy$ is a unit in every $A_\m/\m^j A_\m$. Hence
$x^N=0$ in $A_\m$ by Krull intersection. This holds for every
$x\in\m$, so every localization at a maximal ideal has dimension
zero. A Noetherian ring of dimension at most zero is Artinian
\cite[Tag 00KH]{Stacks}. Since its residue fields here are finite,
a composition series of $A$ as an $A$-module shows that $A$ is finite.

Conversely a nonzero finite ring is a model of \eqref{power}, so its
$H_A$ is supercompact in $\Dim$. In $\Loc$ decompose $A$ as a finite
product of local Artinian rings. The corresponding objects are
supercompact and cover $H_A$, since any map to a local model factors
through a factor. For both theories $H_0$ is initial if zero is
excluded and supercompact otherwise.

Now take a finite cover of a quasi-compact $K$ by objects $H_A$, using
that they generate. We show that each of these $A$ has positive
characteristic. Otherwise there is a prime $\mathfrak q$ avoiding all
nonzero integers, obtained by localizing at them. Choose a maximal
$\m$ above $\mathfrak q$ and let $p$ be its residue characteristic.
Apply \eqref{power} to the integer $p$ on $1$ and pull back to $K$.
Quasi-compactness gives a single bound $N$ on $K$, hence also on
$H_A$. Testing again on $A_\m/\m^j A_\m$ gives $p^N=0$ in $A_\m$.
This contradicts the map $A_\m\to\operatorname{Frac}(A/\mathfrak q)$.
Taking the product of the finitely many characteristics proves the
assertion about $d$.

In particular every quasi-compact object has empty stalk at
$\mathbb Q$. Such objects cannot generate. More precisely, the union
of their images in $1$ is exactly the open
$\bigvee_{d\ge1}(d\cdot1=0)$, since each $H_{\Z/d\Z}$ is quasi-compact.
Already the cover \eqref{power} for a fixed rational prime $p$ on $1$
has no finite subcover, by testing a proposed bound $N$ modulo
$p^{N+1}$. Together with the preceding section this proves all the
claims.
\end{proof}

\paragraph{Acknowledgements.}
Michel Hua's Problem~8 \cite[p.~448]{H} led us to these two theories of rings.
Gemini 4 Neon's \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{note} gave the presheaf argument, the square over $\Z$ and the obstruction at $\mathbb Q$.
GPT-6.3 Astra proved both quasi-compactness criteria, the assertion about noninitial objects and the uniform integer bound.
No human has checked the proofs.

\end{document}